\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Sharp Left-Tail Bounds for the Limiting Quicksort Distribution},pdfauthor={Christopher D. Long}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title{Sharp Left-Tail Bounds for the\\Limiting Quicksort Distribution}
\author{Christopher D. Long}
\date{8 December 2026}

\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ and $f$ be the distribution function and density of the limiting
Quicksort comparison count after centering and division by the input size.
We prove that $\log(-\log F(-x))=x/b+O(1)$, where $b=2-1/\log 2$.
The same bound holds for $f(-x)$ and the tail suprema of all fixed
derivatives, resolving a question of Fill and Hung. The proof assigns a
different tolerance to each nearly balanced split. Stopping the recursion
when the weights become small gives eventual positivity of every fixed
density derivative on the left. We also identify a common continuous
periodic correction on the double logarithmic scale and obtain pointwise
ratios between successive derivatives. Whether the correction is constant
remains open.
\end{abstract}

\section{Results and background}

Let $C_n$ count key comparisons in Hoare's Quicksort~\cite{Hoare} on $n$ distinct keys.
The pivot is uniform at each call, the two recursive calls use independent
randomness, and a partition of size $j$ costs $j-1$ comparisons. Put
\[
 \mu_n=2(n+1)\sum_{j=1}^n\frac1j-4n,\qquad
 \frac{C_n-\mu_n}{n}\ \xrightarrow{\ d\ }\ Z .
\]
Here $\mu_n=\E C_n$ \cite[before (1.1)]{FJ}.
Each key contributes one comparison per ancestor in the corresponding
random binary search tree. Thus $C_n$ is its internal path length.
The convergence follows from R\'egnier \cite[Theorem~1]{Reg}
and R\"osler \cite[Theorem~3.1]{Ros}. Write $F$ and $f$ for the distribution
function and density of $Z$. It will be convenient to reflect the variable,
so that
\[
 X=-Z,\quad L(x)=\Prob(X\ge x)=F(-x),\quad h(x)=f(-x).
\]
All logarithms are natural. The centered variable $X$ has all real
exponential moments and satisfies
\begin{equation}\label{fp}
 X\ \overset d=\ UX_1+(1-U)X_2-g(U),\qquad
 g(u)=1+2u\log u+2(1-u)\log(1-u).
\end{equation}
Here $U$ is uniform on $(0,1)$ and $X_1,X_2$ are copies of $X$, all
independent. See R\"osler \cite[Theorems~2.1 and 4.2]{Ros} and
Fill and Janson \cite[(1.1)--(1.3)]{FJ}. By \cite[Theorems~3.1
and 4.1, Corollary~4.2]{FJ}, $f$ is strictly positive, smooth with
all derivatives bounded, and satisfies a pointwise density equation.

The largest possible increase from the toll $-g$ occurs at the midpoint.
Write
\[
 a=-g(1/2)=2\log 2-1,\qquad b=\frac{a}{\log 2},\qquad
 D_k(x)=\sup_{v\ge x}|L^{(k)}(v)|\quad(k\ge0).
\]
Thus $D_0=L$. For $q=h$ or $q=D_k$ with $k$ fixed, the bounds of
Janson \cite[Theorem~1.1(i)]{J} and Fill and Hung
\cite[Theorems~1.1 and 1.2]{FH} give
\[
 \frac{x}{b}-O(1)\ \le\ \log(-\log q(x))\
 \le\ \frac{x}{b}+\log\log x+O(1).
\]
Fill and Hung \cite[p.~5, Open Problem, (1.19)--(1.20)]{FH2}
asked whether the extra $\log\log x$ can be removed.

\begin{theorem}\label{basic}
For $q=h$ and for $q=D_k$ at every fixed order $k\ge0$,
\[
 \log(-\log q(x))=x/b+O(1)\qquad (x\to\infty).
\]
\end{theorem}

The proof in Section~\ref{sec:elementary} needs no analysis of a
transform. For the finer result define $K(t)=\log\E e^{tX}$.
For $t>0$ and $y\in\R$ put
\begin{equation}\label{rates}
 \Lambda(t)=\lim_{m\to\infty}
   \left(2^{-m}K(2^m t)-ma t\right),\qquad
 I(y)=\sup_{t>0}\{ty-\Lambda(t)\}.
\end{equation}

\begin{theorem}\label{main}
The limit in \eqref{rates} exists. The function $I$ is positive and
convex, $I(y+a)=2I(y)$, and $I'$ is positive and locally Lipschitz.
For each fixed integer $k\ge0$,
\begin{equation}\label{ratios}
 f^{(k)}(-x)\sim I'(x)^k f(-x)
           \sim I'(x)^{k+1}F(-x)\qquad (x\to\infty).
\end{equation}
In particular $f^{(k)}(-x)>0$ for all sufficiently large $x$.
For every $q$ in Theorem~\ref{basic}, and also for $q(x)=f^{(k)}(-x)$,
\begin{equation}\label{periodic}
 \log(-\log q(x))=x/b+P(x)+o(1),\qquad
 P(x)=\log I(x)-x/b .
\end{equation}
The same continuous $a$-periodic function $P$ works at every order.
\end{theorem}

Fill and Hung \cite[Remark~1.3(b), (1.8)]{FH} conjectured a constant
in place of $P$ and noted that even the eventual signs were unknown.
Section~\ref{sec:tree} proves the signs using only Theorem~\ref{basic}
and properties of the law from the literature. Section~\ref{sec:dyadic}
identifies the periodic correction. Section~\ref{sec:slopes} proves the
ratios by showing that the exponential tilts in the stopped recursion
concentrate at a single slope. Section~\ref{sec:open} compares the result
with the formal asymptotics of Knessl and Szpankowski \cite{KS}.

\section{Summable losses at balanced splits}\label{sec:elementary}

Janson \cite[\S3]{J} and Fill and Hung \cite[Lemma~3.1 and
Proposition~3.2]{FH} iterate a nearly balanced split with a tolerance
chosen for the final target $x$. In the logarithm of the resulting lower
bound, a loss incurred $i$ steps from the start carries relative weight
$2^{-i}$. This allows the tolerance to decrease geometrically.

\begin{proof}[Proof of Theorem~\ref{basic}]
For $t\ge0$ let $m(t)=\min\{1,\min_{0\le z\le t}h(z)\}>0$.
We first show, for $t\ge1$ and $0<\delta\le a/2$, that
\begin{equation}\label{one-step}
 m(t+a-\delta)\ge c\,\delta^{3/2}m(t)^2
\end{equation}
with an absolute $c\in(0,1)$. For $t<y\le t+a-\delta$, the reflected
density equation from \cite[Theorem~4.1]{FJ} gives
\[
 h(y)=\int_0^1\int_{\R}
 h(z)h\left(\frac{y+g(u)-uz}{1-u}\right)\frac{\dd z\dd u}{1-u}.
\]
Restrict to $|u-1/2|\le\sqrt\delta/6$. Then $1/3\le u\le2/3$,
and $0\le g(u)+a\le\delta/2$ since $g''\le9$ on that interval.
Thus $s=y+g(u)$ lies between $t-a$ and $t-\delta/2$.
For $|z-s|\le\delta/8$ the second argument differs from $s$ by at most
$\delta/4$. Both arguments belong to $[0,t]$. The retained area in
$(u,z)$ is $\delta^{3/2}/12$, proving \eqref{one-step} on the new
interval. On the old interval $m(t)\le1$ suffices.

Set $t_0=1$, $\delta_i=a2^{-i-1}$ and $t_i=t_{i-1}+a-\delta_i$ for
$i\ge1$. By \eqref{one-step},
\[
 2^{-j}\log\frac1{m(t_j)}
 \le \log\frac1{m(1)}
 +\sum_{i=1}^j 2^{-i}\left(\log\frac1c+\frac32\log\frac1{\delta_i}\right)
 \le C .
\]
Since $1+ja-a/2\le t_j\le1+ja$, the least $j$ with $t_j\ge x$
satisfies $2^j=O(e^{x/b})$. Hence $h(x)\ge\exp(-C'e^{x/b})$
for large $x$. Integration from $x$ to $x+1$ gives the same bound
for $L$ with a changed constant. The cited upper bounds now give
\begin{equation}\label{crude}
 e^{-C e^{x/b}}\le q(x)\le e^{-c e^{x/b}}\qquad(q=h,L)
\end{equation}
for suitable $C>c>0$.

For $k\ge1$ choose a fixed step $d>0$ with $ce^{d/b}>C$.
In the $k$th forward difference of $L$ with step $d$, all terms
after the first have total absolute value at most
$(2^k-1)L(x+d)=o(L(x))$. Iterating the fundamental theorem of calculus
gives $d^kD_k(x)\ge|\Delta_d^k L(x)|\ge L(x)/2$ for large $x$.
The upper bound for $D_k$ in \cite[Theorem~1.2]{FH} completes the proof.
\end{proof}

\section{Stopping the recursion by mass}\label{sec:tree}

We next obtain signs and two-sided bounds for the derivatives. Throughout
the proof let $N=2^m$ and $x=ma+y$, with $y$ in a fixed compact interval
$J$. Estimates will be uniform on $J$ as $m\to\infty$. We write
$\asymp$ for two-sided bounds by positive constant multiples.

\begin{proposition}\label{rough}
For each fixed $j\ge0$, as $x\to\infty$,
\[
 \frac{f^{(j)}(-x)}{f(-x)}\asymp e^{jx/b},\qquad
 \frac{h(x)}{L(x)}\asymp e^{x/b}.
\]
In particular these ratios are positive eventually.
\end{proposition}

\subsection{The stopped tree}

Start with weight one. At each active node of weight $w$ take a fresh
uniform $u$, add $-wg(u)$ to a sum $A$, and split the weight into
$wu$ and $w(1-u)$. Stop each branch at its first weight at most $1/T$,
where $T>1$. Write $M$ for the number of leaves and $w_i$ for their
weights. At generation $l$ in the unrestricted tree the expected sum of
squared weights is $(2/3)^l$. The probability of an active node there
is at most $T^2(2/3)^l$. Thus the tree is finite almost surely. If
$G$ is the number of active generations, then $M\le1+TG$, since
each generation has at most $T$ active nodes. Summing the geometric
tail for $G$ beyond a sufficiently large multiple of $\log(2T)$ yields
\begin{equation}\label{moments}
 \E M^q=O_q\big((T\log(2T))^q\big)
 \qquad(q=1,2,\ldots).
\end{equation}
With independent copies $X_i$ independent of the tree,
\begin{equation}\label{stop}
 X\ \overset d=\ A+S,\qquad S=\sum_{i=1}^M w_iX_i,\qquad
 \sum_i w_i=1,\qquad \max_i w_i\le 1/T .
\end{equation}
Indeed impose also a deterministic generation cutoff, iterate \eqref{fp},
then let the cutoff tend to infinity. The chance that the cutoff affects
the construction tends to zero.

\begin{lemma}\label{shift}
Every finite stopped tree satisfies $A\le b\log T+C$ with an absolute $C$.
\end{lemma}
\begin{proof}
Measure weights in units of $1/T$. For a subtree of scaled weight $t$,
bound its contribution to $TA$ by $B(t)=bt\log t+Ct$ if $t>1$, and
by zero otherwise. If the logarithmic formula is used at both children,
the slack at an internal node is
\[
 B(t)+tg(u)-B(tu)-B(t(1-u))=t(1-H(u)/\log2),
\]
where $H(u)=-u\log u-(1-u)\log(1-u)$. Replacing the formula for a
stopped child of scaled weight $v$ by zero can cost at most
$b\exp(-1-C/b)$, the maximum of $-bv\log v-Cv$. A loss occurs only
if $v<e^{-C/b}$. Choose $C$ so that $e^{-C/b}<1/4$ and twice the
maximum loss is below $1-H(1/4)/\log2$. Whenever there is a loss,
one split proportion is below $1/4$ because $t>1$. The slack covers
both replacements. Induction up the tree gives $TA\le B(T)$.
\end{proof}

\subsection{Discarding trees after differentiation}

Put $T=N/D$ with $D$ a sufficiently large fixed constant.
Since $b\log N=ma$, Lemma~\ref{shift} ensures $z=x-A\ge1$ throughout $J$.
Set $v_i=Nw_i$, so $v_i\le D$ and $\sum_i v_i=N$. Let $p$ denote the
density of $S$ conditional on the tree. Convolution with the summand
of largest weight, at least $1/M$, gives
$\|p^{(j)}\|_\infty\le C_jM^{j+1}$. By \eqref{moments}, differentiation
under the tree average is justified for each fixed order, giving
\begin{equation}\label{mix}
 h^{(j)}(x)=\E p^{(j)}(z).
\end{equation}
We always hold the stopping rule fixed during differentiation.

By \eqref{crude}, $h(x)\ge e^{-C_JN}$ for all large $m$. Fix
$H_0>C_J+2$. Call a tree good at $y$ if
\begin{equation}\label{good}
 \sum_i v_i^2\ge\epsilon N,\qquad 1\le z\le R .
\end{equation}
The constants $\epsilon>0$ and $R$ can be chosen so that on all other
trees $\Prob(S\ge z/2\mid\text{tree})\le e^{-2H_0N}$. Indeed for $B>0$
the exponential bound is
\[
 \exp\left(-NBz/2+\sum_i K(Bv_i)\right)
 \le\exp\left(-NBz/2+C_{B,D}\sum_i v_i^2\right)
\]
because $K(t)=O(t^2)$ near zero. First choose $B>4H_0$, then take
$\epsilon$ small and $R$ large, using $\sum_i v_i^2\le DN$.

For a function $u$ write $\|u\|_r=\sup_{v\ge r}|u(v)|$ in the next
inequality. The half-line Landau--Kolmogorov inequality
\cite[Lemma~2.1]{FH} gives, for $0<l<k$,
\[
 \|u^{(l)}\|_r\le C_{k,l}\|u\|_r^{1-l/k}\|u^{(k)}\|_r^{l/k}.
\]
Apply it to the conditional survival function at $r=z/2$ with
$l=j+1$, $k=2j+2$. On bad trees it gives
$|p^{(j)}(z)|\le C_jM^{j+1}e^{-H_0N}$. By \eqref{moments},
\begin{equation}\label{bad}
 \E\left[\mathbf1_{\rm bad}|p^{(j)}(z)|\right]
 \le e^{-N}h(x)
\end{equation}
for each fixed $j$ and all large $m$. The sets of good and bad trees
are used only after taking the derivatives in \eqref{mix}.

\subsection{A uniform estimate under exponential tilting}

On a good tree choose $s$ by
\begin{equation}\label{saddle}
 z=\frac1N\sum_i v_iK'(s v_i).
\end{equation}
The right side is zero at $s=0$ and strictly increasing. Since
$\sum_i v_i=N$, at least $\epsilon N/2$ of the sum of squares comes
from $v_i\ge\epsilon/2$. There are at least $\epsilon N/(2D^2)$ such
indices. Also $K'(t)\to\infty$, by convexity and unbounded support.
Thus the right side eventually exceeds $R$ uniformly, while it is
bounded above by $K'(sD)$ for $s\ge0$. The solution lies in a fixed
compact subinterval of $(0,\infty)$.

\begin{lemma}\label{local}
On good trees, uniformly for each fixed $j\ge0$,
\[
 \frac{p^{(j)}(z)}{N^j p(z)}=(-s)^j+O_j(N^{-1/2}),\qquad
 (\log p)''(z)\ge-CN.
\]
\end{lemma}
\begin{proof}
Tilt each copy $X_i$ by $\theta_i=sv_i$, multiplying its density at $u$
by $e^{\theta_i u-K(\theta_i)}$. This tilts $S$ by $Ns$, giving it mean
$z$ by \eqref{saddle}. Let $q$ be the tilted density of $\sqrt N(S-z)$.
Its variance is
\[
 V=\frac1N\sum_i v_i^2 K''(\theta_i)\asymp1
\]
by \eqref{good} and strict positivity and continuity of the variance
$K''$ on the compact parameter set. We claim
\begin{equation}\label{ll}
 q(0)=(2\pi V)^{-1/2}+o(1),\qquad \|q^{(j)}\|_\infty=O_j(1).
\end{equation}

Let $\chi_\theta$ be the centered characteristic function of a single
tilted copy. All third absolute centered moments are uniformly bounded
by finiteness of the exponential moments. Thus $|\chi_\theta(u)|\le
e^{-c u^2}$ near zero, uniformly. On each compact annulus the moduli
are uniformly below one by continuity and absolute continuity of the
laws. At infinity they are uniformly $O(1/|u|)$ by integration by
parts. Indeed both tails of $X$ decrease faster than every exponential
by Markov's inequality. Applying the half-line inequality above to each
tail, also after reflection, shows the same for $h$ and $h'$ in absolute
value, since all their derivatives are bounded. Hence the tilted densities
have uniformly integrable absolute derivatives.

The characteristic function of $\sqrt N(S-z)$ under the tilt is
$\prod_i\chi_{\theta_i}(t v_i/\sqrt N)$. On bounded frequency intervals
it equals $e^{-Vt^2/2}+o(1)$ uniformly by Taylor expansion of the
logarithms, since $\sum_i v_i^3\le D^2N$. For $|t|\le c_0\sqrt N$
with small fixed $c_0>0$ its modulus is bounded by $e^{-c_1t^2}$.
For $c_0\sqrt N\le |t|\le C_0\sqrt N$ use the annulus bound on at
least $c_2N$ factors with $v_i\ge\epsilon/2$ to get exponential decay
in $N$. Beyond $C_0\sqrt N$ those factors give the bound
$(C_3\sqrt N/|t|)^{c_2N}$, with $C_0>2C_3$. The last two integrals
tend to zero even with weight $|t|^j$. Fourier inversion proves \eqref{ll}.

For real $u$ the change of measure gives
\[
 p(z+u)=\sqrt N\exp\left(\sum_iK(sv_i)-Ns(z+u)\right)q(\sqrt N u).
\]
Differentiating at $u=0$ and using \eqref{ll} proves the first assertion.
The linear term disappears from the second logarithmic derivative,
leaving $N(\log q)''(0)=O(N)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rough}]
By \eqref{bad} the good trees contribute $(1+o(1))h(x)$ to the density.
For fixed $j$ the leading terms $(-s)^j$ in Lemma~\ref{local} have the
same sign and are bounded away from zero in absolute value. Average
using \eqref{mix} and \eqref{bad}, and recall
$f^{(j)}(-x)=(-1)^jh^{(j)}(x)$. Taking $0\le y\le a$ gives the first
claim since $N\asymp e^{x/b}$. In particular
$c e^{x/b}\le-(\log h)'(x)\le C e^{x/b}$ for large $x$. Integration
bounds $h(x+u)/h(x)$ above by $e^{-c u e^{x/b}}$ for $u\ge0$ and
below by a positive constant for $0\le u\le e^{-x/b}$. Integrating
again yields $L(x)/h(x)\asymp e^{-x/b}$.
\end{proof}
\section{The dyadic limit}\label{sec:dyadic}

By \eqref{crude},
\begin{equation}\label{kgrowth}
 K(t)=bt\log t+O(t)\qquad(t\to\infty).
\end{equation}
For the lower bound restrict to $X\ge b\log t$. For the upper bound
take $L(x)\le C\exp(-c e^{x/b})$ on $x\ge0$ and use
\[
 \E e^{tX}\le1+t\int_0^\infty e^{tx}L(x)\dd x
 \le1+Cbt\,c^{-bt}\Gamma(bt).
\]
Stirling's formula gives \eqref{kgrowth}.

\begin{lemma}\label{transform}
The limit $\Lambda$ in \eqref{rates} exists locally uniformly on
$(0,\infty)$. It is convex and continuously differentiable, with
\begin{equation}\label{dyad}
 \Lambda(2t)=2\Lambda(t)+2at,\qquad
 0\le\Lambda'(t)-\Lambda'(s)\le 2\log(t/s)\quad(0<s<t).
\end{equation}
Moreover $\Lambda'$ maps $(0,\infty)$ onto $\R$.
\end{lemma}
\begin{proof}
Equation \eqref{fp} gives
\[
 e^{K(t)}=\int_0^1\exp\{K(tu)+K(t(1-u))-tg(u)\}\dd u.
\]
By convexity the first two terms sum to at least $2K(t/2)$.
On $|u-1/2|\le t^{-1/2}$ we have $-tg(u)\ge at-C$ for large $t$.
Consequently
\begin{equation}\label{transform-step}
 K(t)\ge 2K(t/2)+at-\tfrac12\log t-C .
\end{equation}
Write $\Lambda_m(t)=K(2^mt)/2^m-ma t$. For fixed $t>0$ the sequence
is bounded by \eqref{kgrowth}, since $a=b\log 2$. By
\eqref{transform-step} its downward increments are at most
$O_t((1+m)2^{-m})$. Their sum is finite, so the sequence converges.
The functions $\Lambda_m$ are convex. Their finite limit is convex and
the convergence is locally uniform, as follows by bounding all secant
slopes on a compact interval by the slopes on two fixed intervals lying
strictly to either side. Shifting $m$ by one gives the scaling in
\eqref{dyad}.

In the integral equation at $Nt$ subtract $Nma t$ in the exponent
on both sides, with $N=2^m$. Restrict the integral to a fixed small
neighborhood of $u\in(0,1)$, take logarithms and divide by $N$.
By local uniform convergence and then shrinking the neighborhood,
\[
 \Lambda(t)\ge\Lambda(tu)+\Lambda(t(1-u))-tg(u).
\]
The scaling gives equality at $u=1/2$. Thus for
$Q(t)=\Lambda(t)-2t\log t$ we have
\[
 Q(tu)+Q(t(1-u))\le Q(t)+t=2Q(t/2).
\]
Continuity and midpoint concavity imply concavity of $Q$. Convexity
of $\Lambda$ and concavity of $Q$ order the two one-sided derivatives
of $\Lambda$ in opposite ways. They therefore agree, and the same two
properties give the bounds on increments in \eqref{dyad}. In particular
$\Lambda'$ is continuous. Since $\Lambda'(2t)=\Lambda'(t)+a$, it
takes every real value.
\end{proof}

The function $r(t)=\Lambda(t)/t-b\log t$ satisfies $r(2t)=r(t)$ and
is continuous, hence bounded. Thus $\Lambda(t)/t$ tends to $-\infty$
at zero and to $+\infty$ at infinity. For each $y\in\R$, the supremum
defining $I(y)$ is finite, positive and attained at an interior point
$s$ with $\Lambda'(s)=y$. In particular $I$ is convex and continuous.
Since each maximizing slope is positive, $I$ is strictly increasing.
Substitution of $2s$ for $t$ in \eqref{rates} gives $I(y+a)=2I(y)$.

\begin{proposition}\label{ld}
Locally uniformly in $y\in\R$, for $N=2^m$,
\[
 N^{-1}\log L(ma+y)\longrightarrow-I(y),\qquad
 N^{-1}\log h(ma+y)\longrightarrow-I(y).
\]
\end{proposition}
\begin{proof}
For the first limit, the exponential Markov bound gives the upper
limit at most $-I(y)$. For the reverse inequality fix $\delta>0$ and
take $s>0$ with $\Lambda'(s)=y+\delta$. Tilt the law of $X$ by the
factor $\exp\{Ns(X-ma)-N\Lambda_m(s)\}$. Under this law the probability
of $y<X-ma<y+2\delta$ tends to one. Indeed for $0<\eta<s$ the upper
limits of the normalized log probabilities of escape below and above
are bounded respectively by
\[
 \Lambda(s-\eta)-\Lambda(s)+\eta y,\qquad
 \Lambda(s+\eta)-\Lambda(s)-\eta(y+2\delta).
\]
Both are $-\eta\delta+o(\eta)$ as $\eta\downarrow0$.
Undoing the tilt on the indicated interval gives lower limit at least
$-I(y+\delta)-s\delta$. The choices of $s$ stay bounded as
$\delta\downarrow0$ by Lemma~\ref{transform}. This proves the first
limit. Monotonicity in $y$ and continuity of $I$ make it uniform on
compact intervals by a finite mesh. The second limit follows from
Proposition~\ref{rough}, since the two logarithms differ by $O(m+1)$
on such intervals.
\end{proof}

\section{Concentration of the slopes}\label{sec:slopes}

The last proposition is a statement about logarithms. To recover
derivatives we return to the good trees of Section~\ref{sec:tree}.
Fix a compact interval $J$ and use the same cutoffs throughout it.

\begin{lemma}\label{curvature}
The function $I$ is differentiable, with $I'>0$ locally Lipschitz.
\end{lemma}
\begin{proof}
Write $H_N(y)=\log h(ma+y)$, and give the tree law weight $p(z)/h(x)$
to obtain a probability measure $\nu_y$. Put $G_y$ equal to the set of
good trees and $R_p=p'(z)/p(z)$. By \eqref{mix},
\[
 H_N''(y)=\frac{\E p''(z)}{h(x)}
          -\left(\frac{\E p'(z)}{h(x)}\right)^2 .
\]
On $G_y$, Lemma~\ref{local} gives $p''/p\ge R_p^2-CN$ and
$|R_p|=O(N)$. The bad parts of both quotients are $O(e^{-N})$
by \eqref{bad}. Hence
\[
 H_N''(y)\ge
 \int_{G_y} R_p^2\dd\nu_y-
 \left(\int_{G_y}R_p\dd\nu_y\right)^2-CN-o(1)\ge-C'N ,
\]
by Cauchy--Schwarz and $\nu_y(G_y)\le1$. Passing to the limit in the
convex functions $H_N(y)/N+C'y^2/2$ shows that $-I(y)+C'y^2/2$ is
convex on $J$. Since $I$ is also convex, its one-sided derivatives
coincide in the interior and $0\le I'(v)-I'(u)\le C'(v-u)$ for
interior points $u<v$. The interval is arbitrary. Any maximizer in
\eqref{rates} is a subgradient of $I$ and therefore equals $I'(y)$,
which is positive.
\end{proof}

\begin{lemma}\label{concentration}
For every $\eta>0$ there exists $c_\eta>0$ such that, uniformly on
$J$ for all sufficiently large $m$,
\[
 \nu_y\big\{\text{good trees with }|s-I'(y)|\ge\eta\big\}
 \le e^{-c_\eta N},
\]
where $s$ is the solution of \eqref{saddle}.
\end{lemma}
\begin{proof}
For a tree good at $y$ and $|d|\le1/2$, the same weights satisfy the
square bound in \eqref{good} and $1/2\le z+d\le R+1$. The proof of
Lemma~\ref{local} works throughout this enlarged interval with new
uniform constants. Taylor's formula with its curvature bound and the
estimate of $R_p$ at the initial point give
\[
 p(z+d)\ge p(z)\exp\{-Nsd-CNd^2-C\sqrt N\,|d|\}.
\]
For $s\ge I'(y)+\eta$ use $d<0$, and for $s\le I'(y)-\eta$ use $d>0$.
In either case let $E$ denote the corresponding subset of good trees.
Integrating over $E$, using the original tree law also at $x+d$, yields
\[
 \frac{h(x+d)}{h(x)}
 \ge \nu_y(E)\exp\{-NI'(y)d+N\eta|d|-CNd^2-C\sqrt N\,|d|\}.
\]
By Proposition~\ref{ld} on an enlargement of $J$ and convexity of $I$,
the left side is at most $\exp\{-NI'(y)d+o(N)\}$. Take $|d|$ fixed
and sufficiently small compared with $\eta$ and add the two bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Average the first estimate of Lemma~\ref{local} over good trees with
measure $\nu_y$. Their mass tends uniformly to one by \eqref{bad}.
The slopes are uniformly bounded there, so Lemma~\ref{concentration},
followed by $\eta\downarrow0$, gives
\begin{equation}\label{avg}
 \frac{h^{(j)}(ma+y)}{N^j h(ma+y)}=(-I'(y))^j+o(1)
\end{equation}
locally uniformly for each fixed $j$, using \eqref{bad} again for the
omitted derivatives.

Take $0\le y\le a$ and $x=ma+y$. Integrating \eqref{avg} with $j=1$
gives $h(x+u/N)/h(x)=e^{-uI'(y)}+o(1)$ uniformly on each bounded
interval of $u\ge0$. For all $u\ge0$ this ratio is bounded by $e^{-cu}$
by the proof of Proposition~\ref{rough}. Therefore
\[
 \frac{NL(x)}{h(x)}=\int_0^\infty\frac{h(x+u/N)}{h(x)}\dd u
 =\frac{1}{I'(y)}+o(1)
\]
uniformly in $y$. Since $I'(x)=NI'(y)$, reflection gives \eqref{ratios}.

By Proposition~\ref{ld} and the positive minimum of $I$ on $[0,a]$,
$-\log L(x)\sim I(x)$. The same follows for each $f^{(j)}(-x)$ by
\eqref{ratios} since $\log I'(x)=O(x)$ and $I(x)\asymp e^{x/b}$.
For $k\ge1$, $L^{(k)}(x)=(-1)^k f^{(k-1)}(-x)$. Its magnitude is
eventually decreasing by positivity at orders $k-1$ and $k$. Thus the tail
supremum equals its endpoint value for large $x$. Taking logarithms
and using $I(x+a)=2I(x)$ proves \eqref{periodic}.
\end{proof}

\begin{corollary}\label{fh-limits}
The expression inside the limsup in Fill and Hung
\cite[(5.2) and Remark~5.2]{FH} tends to zero. More precisely, for each
fixed $k\ge0$,
\[
 \log(-\log D_k(x))-\log(-\log D_{k+1}(x))
 \sim\frac{x}{b I(x)}.
\]
The limsup in \cite[(5.1)]{FH} equals $-\min_{[0,a]}P$ at every order.
It is a limit if and only if $P$ is constant.
\end{corollary}
\begin{proof}
By the endpoint identity just proved, $D_{k+1}(x)/D_k(x)\sim I'(x)$
also for $k=0$. Thus $\log(D_{k+1}(x)/D_k(x))=x/b+O(1)$ by the scaling
of $I'$. Apply the mean value theorem to the logarithm between
$-\log D_k(x)$ and $-\log D_{k+1}(x)$, both asymptotic to $I(x)$.
For \cite[(5.1)]{FH}, the expression inside the limsup is $-P(x)+o(1)$
by \eqref{periodic}. Every phase recurs arbitrarily far out.
\end{proof}

The proof also gives a limited form of log-concavity. For each fixed
$d>0$ and $j\ge0$ put $q(x)=f^{(j)}(-x)$. Then for all large $x$,
\[
 \frac{q(x-d)q(x+d)}{q(x)^2}\le\exp(-c_d e^{x/b})
\]
with $c_d>0$. Indeed $\Lambda'(I'(y))=y$, so \eqref{dyad} implies
$I'(y+v)\ge e^{v/2}I'(y)$ for $v>0$. The second difference
$I(y+d)+I(y-d)-2I(y)$ has positive minimum on $[0,a]$. Now use
$-\log q(x)\sim I(x)$ and dyadic scaling. The threshold depends on
$d$, so this does not settle log-concavity even in the far left tail.
\section{The constant and the prefactors}\label{sec:open}

Knessl and Szpankowski \cite[(63), p.~55, and (86), p.~59]{KS}
give formal predictions which in our notation read
\begin{align}
 e^{K(t)}&\sim \frac{2\sqrt2}{\sqrt{\pi\log2}}\,\sqrt t\,
              \exp(bt\log t-\beta t), \label{ks-mgf}\\
 h(x)&\sim B\,\frac{D}{b}e^{x/b}\exp(-D e^{x/b}),\qquad
 L(x)\sim B\exp(-D e^{x/b}), \label{ks-tail}\\
 D&=\frac b e\,e^{\beta/b},\qquad B=\frac{2}{\pi\sqrt a}.\notag
\end{align}
Here $\beta$ is undetermined. Equation \eqref{ks-mgf} uses their
$w=-t$, and \eqref{ks-tail} uses their $y=-x$ followed by integration
of the density. See also Janson \cite[(1.6)]{J}.

Constancy of $P$ is equivalent to constancy of
$r(t)=\Lambda(t)/t-b\log t$. If $r=-\beta$, optimization in
\eqref{rates} gives $I(y)=D e^{y/b}$. Conversely, a constant $P$
makes $I$ a pure exponential, and
$\Lambda(t)=\sup_y(ty-I(y))$ by taking $y=\Lambda'(t)$. This forces
$r$ to be constant. The scaling and curvature conditions alone permit
small oscillations. For example
\[
 \widetilde\Lambda(t)=bt\log t+\epsilon t
       \cos(2\pi\log t/\log2)
\]
has the same scaling and $0<t\widetilde\Lambda''(t)<2$ for sufficiently
small nonzero $\epsilon$. It satisfies the limiting split inequality
by the midpoint argument in Lemma~\ref{transform}. This example makes
no assertion about which limit the exact integral equation selects.

There is a one-sided bound on the error. Apply \eqref{transform-step}
at $2^jt$ for $j\ge1$, divide by $2^j$ and telescope the normalized
differences. For large $t$ this gives
\[
 K(t)\le\Lambda(t)+
 \sum_{j\ge1}2^{-j}\big(\tfrac12\log(2^jt)+C\big)
 =\Lambda(t)+\tfrac12\log t+O(1).
\]
The curvature bound in the proof of Lemma~\ref{curvature} removes the
square-root loss that would result from applying Markov's inequality.

\begin{corollary}
For all sufficiently large $x$,
\[
 L(x)\le C e^{-I(x)},\qquad
 0<f^{(k)}(-x)\le C_k I'(x)^{k+1}e^{-I(x)}\qquad(k\ge0),
\]
where the threshold may depend on the fixed order $k$.
\end{corollary}
\begin{proof}
Write $x=ma+y$, $0\le y\le a$, and take $t=I'(x)\asymp N=2^m$.
On $|u|\le t^{-1/2}$ the proof of Lemma~\ref{curvature} on
$[-1,a+1]$ gives $(\log h)''(x+u)\ge-Ct$. Consequently, with
$\ell=t+(\log h)'(x)$,
\[
 e^{K(t)}\ge h(x)e^{tx}\int_{-1/\sqrt t}^{1/\sqrt t}
       e^{\ell u-Ctu^2}\dd u
 \ge c\,t^{-1/2}h(x)e^{tx}.
\]
The last inequality pairs opposite arguments and uses
$\cosh(\ell u)\ge1$. Combining with the preceding bound for $K(t)$
gives $h(x)\le C t\exp(\Lambda(t)-tx)=C t e^{-I(x)}$.
Now use \eqref{ratios}.
\end{proof}

Even if $P$ is constant,
\eqref{periodic} controls $-\log L(x)$ only up to $o(I(x))$.
The conjectured multiplicative equivalents \eqref{ks-mgf}--\eqref{ks-tail}
require finer estimates. In particular their absolute prefactors
remain unproved.

\paragraph{AI assistance.}
OpenAI Codex contributed proof arguments and manuscript text, and
assisted with literature searches and internal checks.

\end{document}